\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=29mm,a4paper]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[bookmarksnumbered,colorlinks,allcolors=MidnightBlue]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\Spin}{\operatorname{Spin}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\PSO}{\operatorname{PSO}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\corestr}{\operatorname{cor}}

\newcommand{\cd}{\operatorname{cd}}
\newcommand{\an}[1]{\langle #1\rangle}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\N}{\mathrm N}
\newcommand{\kk}{k^{\mathrm{sep}}}
\newcommand{\quat}[1]{\SL_1(#1)}
\usepackage{booktabs}
\hypersetup{pdftitle={Serre's Conjecture II in Type E7}}
\title{\vspace{-1em}\bfseries Serre's Conjecture II in Type \texorpdfstring{$E_7$}{E7}}
\author{Dongzhe Zheng}
\date{}
\hypersetup{pdfauthor={Dongzhe Zheng}}
\begin{document}
\maketitle
\vspace{-1.55em}

\begin{abstract}
We prove Serre's Conjecture II (1962) for groups of type $E_7$.
Every torsor under a simply connected group of this type over a field
of cohomological dimension at most two has a rational point. In
characteristic $p>0$ we use Kato's convention for the $p$-dimension.
The remaining case in characteristic zero is that of a Tits algebra
of index eight. We determine which quaternion algebras give forms of
a root $\SL_2$ in the group and show that any two groups with the same
Tits class have such a subgroup in common. The construction uses a pencil
of quadratic forms in ten variables and a change of root subgroup inside
a group of type $D_4$. In characteristic zero the Tits class gives a
bijection with the two-torsion Brauer classes of index at most eight.
We pass to positive characteristic by the transfer theorem of
Izquierdo and Lucchini Arteche. Together with the known cases, this
proves Conjecture II for semisimple simply connected groups with no
factor of type $E_6$, $E_8$ or trialitarian $D_4$.
\end{abstract}

\section{Introduction}

In his 1962 Brussels lecture, Serre asked whether every torsor under
a semisimple simply connected group over a perfect field of
cohomological dimension at most two has a rational point
\cite{serre}. For inner forms of the special linear group the conjecture
concerns reduced norms. If $A$ is
a central simple algebra over $k$ and $a\in k^\times$, the equation
\[
                         \operatorname{Nrd}_A(x)=a
\]
defines a torsor under the group $\SL_1(A)$ of elements of reduced
norm one. Thus the conjecture in this case says that every nonzero
scalar is a reduced norm.

The work of Merkurjev and Suslin settled this case. In 1995
Bayer-Fluckiger and Parimala proved the conjecture over perfect fields
for the classical groups, excluding trialitarian $D_4$, and for
$G_2$ and $F_4$ \cite{bfp}. In 2001 Gille established it for
quasi-split absolutely almost simple groups other than $E_8$
\cite{g01}. For these developments see also \cite{survey,ila}.
In type $E_7$ the quasi-split group is split. The question for the
other forms depends on a central simple algebra attached to the
minuscule representation.

Let $H^1(k,G)$ denote the pointed set of isomorphism classes of $G$-torsors
over a field $k$. We write $\cd k$ for the cohomological dimension,
with the convention of \cite[Definition~2.1]{ila} in positive characteristic,
recalled in Section~\ref{applications}.

\begin{thm}\label{main}
If $\cd k\le 2$ and $G$ is a simply connected absolutely almost simple
$k$-group of type $E_7$, then $H^1(k,G)=1$.
\end{thm}

Write $\Br(k)[2]$ for the subgroup of the Brauer group killed by two.
The \emph{index} $\ind A$ of a Brauer class $A$ is the degree of its
division algebra. All forms of $E_7$ are inner. The projective representation
associated with the $56$-dimensional minuscule representation descends to
$k$, in the sense that its endomorphism algebra descends to a central
simple algebra. Its Brauer class $D=D(G)$ is the Tits class in
$\Br(k)[2]$, since the central character generates the character group
of the center $\mu_2$, the group of square roots of unity. Thus $\ind D$ divides $56$ and is a power of two.
Hence the possible indices are $1,2,4,8$. Gille proved
Theorem~\ref{main} in characteristic zero for the first three
\cite[Theorem~5.4]{survey}, \cite[Theorem~8.3.2]{gillebook}.

For index eight Gille isolated a question about embeddings
\cite[pp.~19--21]{talk}. Let $z\in H^1(k,G)$ and write $\,{}_zG$ for
the group obtained by twisting $G$ by $z$ through conjugation. The
two groups have the same Tits class. Over a separable closure,
each root and its negative generate a copy of $\SL_2$. Suppose that
one can find a single $k$-form of $\SL_2$ which occurs in this way in
both $G$ and $\,{}_zG$. Conjugating the two embeddings into one another
reduces $z$ to a torsor under the centralizer, a simply connected
classical group of type $D_6$. The theorem of Bayer-Fluckiger and
Parimala applies to this group. Finding an embedding in either group
separately leaves a choice of quaternion algebra. We show that the
two sets of choices coincide by determining each of them explicitly.

From here to the end of Section~\ref{pairs}, $k$ has characteristic
zero and $\cd k\le2$. We use the same letter for a central simple
algebra and its Brauer class in additive formulas. A Brauer class
is called quaternion if its index is at most two, so the zero class
is included. A root quaternion of $G$
is a quaternion algebra $Q$ admitting a $k$-embedding
$\quat Q\hookrightarrow G$ which over a separable closure $\kk$ is the
rank-one subgroup generated by a root and its negative. Over $k$ every form of $\SL_2$ is of the form $\quat Q$, with $Q$
unique up to isomorphism.

\begin{thm}\label{classification}
Let $k$ be a field of characteristic zero with $\cd k\le2$.
The assignment $G\mapsto D(G)$ gives a bijection from the $k$-isomorphism
classes of simply connected groups of type $E_7$ to the classes in
$\Br(k)[2]$ of index at most eight. For each such group $G$, its root
quaternions are exactly the quaternions $Q$ for which
\[
                              \ind(D(G)+Q)\le4 .
\]
\end{thm}

For example, by Merkurjev's decomposition theorem an index-eight class
can be written $D=Q_1+Q_2+Q_3$ with quaternion summands. The condition
on $Q$ in Theorem~\ref{classification} says precisely that $Q$ may
occur as one of the three summands in some such decomposition. Every
choice of the first summand therefore gives an embedding in $G$.
The proof uses different decompositions of the remaining biquaternion algebra.

Let $Q$ be a root quaternion in the index-eight case and
put $B=D+Q$. On the $D_6$ centralizer,
$B$ is the descent class of the $12$-dimensional vector representation,
so its index divides $12$. Since $D=B+Q$ has index eight, this forces
$\ind B=4$.

If a quadratic field
$K=k(\sqrt r)$ reduces this index and $r$ is a sum of two squares, we
can replace $Q$ by any quaternion $Q_1$ such that $Q_1+Q$ splits over
$K$. The choice of a decomposition $B=P+R$ must meet two requirements.
The field $K$ must split $P$, and one needs a quaternion $C$ over $K$
whose corestriction is $P+Q$ and which shares a quadratic subfield
with $R_K$. Choosing $P$ first leaves little control over the second
condition. We choose the two factors together by a pencil of quadratic forms
(Lemma~\ref{pencil}) and quadratic transfer (Proposition~\ref{transfer}).
This produces a subgroup of type $D_4$ in which the replacement is
possible. Three such replacements suffice to reach a prescribed root
quaternion once a suitable quadratic subfield is common to the two
quaternions (Proposition~\ref{three}).

To apply this to a prescribed $Q'$, choose a quadratic subfield
of $Q'$ generated by the square root of a sum of two squares.
Descent of opposite parabolics supplies a first root quaternion
containing this same field. Thus the construction applies to $G$ and
its twist with the same prescribed $Q'$. Section~\ref{pairs} uses
the resulting vanishing of $H^1$ to classify the groups, and
Section~\ref{applications} treats positive characteristic and the
norm groups in the higher form of Serre's conjecture.

\subsection*{Quadratic forms and notation}

A subscript on an algebra or form denotes scalar extension. For nonzero scalars $a,b$ the symbol
$(a,b)$ denotes the quaternion algebra with anticommuting
generators of squares $a,b$. The diagonal form with entries $a_i$ is
denoted by $\an{a_1,\dots,a_n}$, juxtaposition of forms denotes tensor
product, and scalar multiplication denotes rescaling. For an extension
$L/k$, we use $\Tr_{L/k}$ and $\mathrm N_{L/k}$ for the trace and norm,
and $\corestr_{L/k}$ for corestriction of Brauer classes. We use
classical Serre II for simply connected classical groups, including
inner and quadratic outer forms of type $D_4$ \cite{bfp}.

We write $\Spin$ for the simply connected spin group and $\PSO$ for the adjoint special orthogonal group in even dimension. Put $n_a=\an{1,-a}$, $N_P$ for the reduced norm of a quaternion $P$ and $\phi_P$ for the quadratic form $x\mapsto x^2$ on its pure quaternions. Thus
\[
      N_P=\an1\perp-\phi_P,\qquad
      \phi_{(a,b)}=\an{a,b,-ab}.
\]
A nonzero value of $\phi_P$ is called a slot. For a division quaternion $Q$, a slot $a$ is nonsquare, and $Q$ splits over $k(\sqrt a)$. Conversely, a quadratic splitting field embeds in $Q$, so its defining square class is a slot. In particular, if two quaternions share a slot $a$, write them as $(a,b)$ and $(a,c)$. Their sum is $(a,bc)$ in $\Br(k)[2]$. We take the discriminant in dimension $m$ to be $(-1)^{m(m-1)/2}$ times the determinant modulo squares. In particular, it is the negative of the determinant for a binary form. We use $[\,]$ for Witt classes.

For a linear functional $\lambda:K\to k$ on a finite extension, the transfer $\lambda_*q$ is the form $v\mapsto\lambda(q(v))$ on the underlying $k$-space. The following facts apply over $k$ and its finite extensions.
\begin{itemize}
\item The fundamental ideal $I$ of even-dimensional classes in the Witt ring satisfies $I^3=0$, and $I^2$ is identified with $\Br(k)[2]$ by the Clifford invariant. Over the rational function field $k(x)$ one has $I^4=0$. These follow from the norm residue theorem for quadratic forms \cite{ekm}, the bound on cohomological dimension after adjoining a variable and the Arason--Pfister Hauptsatz. Indeed $I^j/I^{j+1}$ is the mod-two Galois cohomology in
degree $j$, so the indicated powers equal every higher power. Their
intersection is zero. For any form $q$ in $I^2(k)$ and any $a\ne0$
we have $[q]-[a q]=[n_a q]=0$. Equality in the Witt ring and equality
of dimension give $q\simeq a q$. Rescaling a single nonzero value shows
that every such nonsingular form of positive dimension represents
every nonzero scalar.
\item For a class $B$ of index four let $q_B$ be its Albert form, the anisotropic six-dimensional form in $I^2$ with class $B$. If $R+P=B$ with $R,P$ quaternion, $\phi_R\perp-\phi_P$ is such a form. An $I^2$ form of dimension six with quaternion invariant is isotropic by comparison with the quaternion norm. For index eight we use the triquaternion decomposition theorem of Merkurjev \cite[Thm.~3.1]{barry}. There is an anisotropic form $q_D$ of dimension eight in $I^2$ with class $D$. To construct it, sum three quaternion norms, cancelling at least one hyperbolic plane at each addition by universality. A smaller dimension is excluded by the degree of the Clifford components.
In fact for a nonsingular form in $I^2$ of dimension $2m$ these
components have degree $2^{m-1}$. In particular a form of dimension six
in $I^2$ is isotropic exactly when its Clifford class has index at most
two. If it is isotropic, cancel a hyperbolic plane and use the degree
bound. Conversely, if the index divides two, a four-dimensional
quaternion norm has the same Witt class.
\item For a quadratic extension $K/k$ and a nonzero $k$-linear functional $\lambda:K\to k$, transfer on $I^2$ commutes with Clifford invariant and corestriction \cite{transfer}. Indeed one can absorb $a$ in $\lambda(x)=\Tr(ax)$ into the transferred form and use that two-fold Pfister forms generate $I^2$ additively. Their scalar multiples have the same Clifford invariant. The transfer of $\an1$ by the coefficient of the square root is hyperbolic.
\end{itemize}

\section{The two-slot construction}

The next lemma finds, in a given quaternion algebra, a quadratic
subfield whose defining class satisfies a prescribed norm condition.

\begin{lem}\label{slots}
Let $Q$ be a division quaternion and $b\in k^\times$. If $b$ is nonsquare, there is a slot of $Q$ of the form $1-bt^2$ with $t\ne0$. In particular each division quaternion has a slot which is a sum of two squares.
\end{lem}
\begin{proof}
The five-dimensional form $\phi_Q\perp-n_b$ has Witt class $\an b-N_Q$, so is isotropic by universality. The smooth projective quadric is rational, and we can make both binary coordinates nonzero by density. Divide by the square of the first coordinate. If $-1$ is not a square, take $b=-1$. If $-1=i^2$ in $k$, every $c\in k$ is a sum of two squares,
\[
  c=\big((c+1)/2\big)^2+\big(i(c-1)/2\big)^2 .
\]
\end{proof}

\begin{lem}[Simultaneous choice]\label{pencil}
Let $K=k(\sqrt r)$ be quadratic, $B=(r,p_0)+R_0$ of index four with $R_0$ quaternion. Assume $\ind B_K=2$. For \emph{each} $\gamma\in K^\times$ there is a $p\in k^\times$ such that
\[
        P=(r,p),\qquad R=B+P\ \text{is quaternion},
           \qquad p\gamma\ \text{is a slot of }R_K .
\]
\end{lem}
\begin{proof}
The four-dimensional form $\psi=\phi_{R_0}\perp\an{-r}$ is anisotropic since $(R_0)_K$ is division. Its Witt class is $[n_r]-[N_{R_0}]$. We claim that
\begin{equation}\label{two}
       \phi_{(R_0)_K}(v)=p_0\gamma \psi(w),
          \qquad v\in K^3,\quad w\in k^4
\end{equation}
has a nonzero solution. With $x$ an indeterminate, apply $u_0+u_1\sqrt r\mapsto u_0+xu_1$ to the difference of the two sides. This is the pencil of the two scalar equations over $k$. Set $u=x^2-r$ and let $a$ be the image of $p_0\gamma$. As the transfer of $\an1$ has Gram matrix $\left(\begin{smallmatrix}1&x\\x&r\end{smallmatrix}\right)$, the ten-dimensional pencil has Witt class
\begin{align*}
 [n_u\phi_{R_0}]-[a \psi]
 &= [n_u]-[a n_r]+[(\an a-n_u)N_{R_0}]\\
 &= [n_u]-[a n_r]+[au N_{R_0}].
\end{align*}
Indeed $\an a-n_u-\an{au}=-n_a n_u$ in the Witt ring, and $I^4(k(x))=0$. The last representative has dimension eight. Thus the pencil is isotropic over $k(x)$.

Take a nonzero isotropic polynomial vector of least degree for a pencil $q_0+xq_1$. Its leading coefficient $z$ is isotropic for $q_1$. If $q_0(z)\ne0$ and the degree is positive, comparison of the next coefficient shows that reflection in $z$ for the pencil cancels the leading term. Writing $y$ for the next coefficient, we have $2q_1(z,y)=-q_0(z)$ for the polarized form with $q_1(z,z)=q_1(z)$. If the vector is $f=x^m z+x^{m-1}y+\cdots$, the reflected vector is
\[
 f-\frac{2q_0(f,z)+2xq_1(f,z)}{q_0(z)}\,z .
\]
The numerator has coefficient $2q_0(z)+2q_1(y,z)=q_0(z)$ at $x^m$ and no higher term. This contradicts minimality. Thus the two forms have a common nonzero zero, as in the Amer--Brumer argument.

In \eqref{two} both forms are anisotropic over their respective fields. Hence $m=\psi(w)\ne0$. Take $p=p_0m$. The form $\psi\perp-m n_r$ is isotropic since $\psi$ represents $m$.
It belongs to $I^2$, since its Witt class is
\[
       [n_m n_r]-[N_{R_0}] .
\]
The Clifford invariant is $R_0+(r,m)=B+(r,p)$. Its anisotropic part has dimension at most four, so this class $R$ is quaternion. Since $B=P+R$ has index four neither summand splits. Finally $R_K=(R_0)_K$ and \eqref{two} gives the claimed slot.
\end{proof}

The next proposition explains the parameter $\gamma$ in
Lemma~\ref{pencil}. To obtain a corestriction we write a six-dimensional form in $I^2(k)$
as the transfer of a ternary form. To prescribe a quadratic subfield
of the resulting quaternion we must prescribe one diagonal entry of
the ternary form as well.

\begin{prop}[The quadratic transfer]\label{transfer}
Let $B\in\Br(k)[2]$ have index four and let $Q$ be quaternion.
Let $K=k(\sqrt r)$ be quadratic. Assume
\[
  \ind B_K=2,\qquad Q_K\ \text{is division},\qquad (r,-1)=0.
\]
There are quaternions $P,R$ over $k$ and $C$ over $K$ with
\begin{equation}\label{transferout}
   P=(r,p),\qquad P+R=B,\qquad
   \corestr_{K/k} C=P+Q,\qquad \ind(C+B_K)\le2 .
\end{equation}
\end{prop}
\begin{proof}
As $\ind B_K=2$, $K$ embeds in the division representative of $B$. It lies in a quaternion subalgebra by \cite[Prop.~3.2]{barry}. Thus $B=(r,p_0)+R_0$ with $R_0$ quaternion. Use Lemma~\ref{slots} to choose
\[
 e=1-rt^2\quad\text{a slot of }Q,\quad t\ne0,\qquad
 F=k(\sqrt e),\quad \alpha=1+t\sqrt r,\quad \beta=2(1+\sqrt e).
\]
Since $Q_F$ splits and $Q_K$ is division, $K$ and $F$ are
distinct quadratic fields, with biquadratic compositum $KF$. Now
$\mathrm{N}_{K/k}\alpha=e$ and $\mathrm{N}_{F/k}\beta=4rt^2$.
The identity $\alpha+e/\alpha=2$ gives
$\beta/\alpha=(1+\sqrt e/\alpha)^2$ in $KF$.

The only use of $(r,-1)=0$ in this construction is that $4rt^2$ is a norm from $K$. Here $-r$ is the norm of $\sqrt r$, and $-1$ is a norm
by the quaternion norm criterion. Choose $v\in K^\times$ of norm
$4rt^2$ with $\rho=\Tr_{F/k}\beta+\Tr_{K/k}v\ne0$. This excludes
at most two points on a rational conic with infinitely many $k$-points.
As the two norms agree, the quadratic equation of $\beta$ gives
\[
       \mathrm{N}_{KF/F}(\beta+v)=\rho\beta.
\]
Use Lemma~\ref{pencil} with $\gamma=\rho\alpha$ to choose $P,R,p$. We obtain slots
\[
 s=p\rho\alpha\text{ of }R_K,\qquad
 s'=p\rho\beta\text{ of }P_F=(r,s')_F .
\]
They have the same square class over $KF$. Their norm classes are $e$ and $r$, respectively. To check the second slot, note that $\rho\beta$ is a norm from $KF/F$, so $(r,s')_F=(r,p)_F$.

Put $X=P+Q$ and take $q_X=\phi_P\perp-\phi_Q$, a six-dimensional
form in $I^2(k)$ with Clifford invariant $X$. Since $Q_F$ is split,
$X_F=P_F$ is quaternion and $(q_X)_F$ is isotropic.
Write $\lambda:K\to k$ for the coefficient of $\sqrt r$. We claim that
\[
               q_X\simeq \lambda_*\an{s}\perp\Theta .
\]
If $s=s_0+s_1\sqrt r$,
the matrix of $\lambda_*\an s$ in the basis $1,\sqrt r$ is
\[
  \begin{pmatrix}s_1&s_0\\s_0&rs_1\end{pmatrix}.
\]
Its discriminant is $s_0^2-rs_1^2=\N_{K/k}s$, of square class $e$.

First suppose $\ind X=4$. Then $q_X$ is anisotropic over $k$.
Write a nonzero
isotropic vector as $x+\sqrt e\,y$ with $x,y$ over $k$. Then $x,y$
are perpendicular and $q_X(x)=-e q_X(y)$. Anisotropy over $k$ shows
that they span a plane of discriminant $e$.
Binary forms with the same discriminant are similar. Since
$I^3(k)=0$, every scalar multiple of $q_X$ has the same Witt class
and dimension as $q_X$, so the embedded plane can be rescaled as required.

If $\ind X<4$, then $X_K=Q_K$ is division, so $\ind X=2$.
The form $q_X$ is the orthogonal sum of a hyperbolic plane and a
quaternion norm. Both summands are universal. After diagonalizing
$\lambda_*\an{s}$, represent one entry in each summand. This
proves the claim in the second case.

The complement $\Theta$ has discriminant $e$. Over $F$ the binary
summand is hyperbolic, so the Clifford components of $\Theta_F$
have class $X_F=P_F$. This argument allows $P_F$ to be split.
In that case its trace-zero matrices still represent $s'$ by squaring,
for instance via $\left(\begin{smallmatrix}0&s'\\1&0\end{smallmatrix}\right)$.

Over $F$, the algebra with involution $\operatorname{End}(\Theta)$ is the tensor product of two quaternion algebras with canonical involutions. These are the two Clifford factors, interchanged by the nontrivial automorphism of $F/k$, by the degree-four correspondence \cite[(15.7)]{kmrt}. Equivalently their trace-zero spaces are the two simple ideals of the skew Lie algebra after extension to $F$. Take a pure $i$ with $i^2=s'$ in one factor and let $i'$ be its conjugate in the other. The operator
\[
                 J=\frac{ii'}{2p\rho t}
\]
is defined over $k$, since the conjugation interchanges the two
commuting operators $i,i'$. Each is skew-adjoint, so $J$ is
selfadjoint, and
\[
             J^2=\frac{\N_{F/k}s'}{4p^2\rho^2 t^2}=r.
\]
Its two eigenspaces over $K$ are interchanged by conjugation and
are therefore binary. They are orthogonal by selfadjointness. After further extension to $KF$, the skew operator $i$ preserves both and has square $s'$, so their discriminants are $s'$ modulo squares over $KF$.
On a binary space $\an{a,b}$ a skew-adjoint matrix has the
form $\left(\begin{smallmatrix}0&bu\\-au&0\end{smallmatrix}\right)$
and has square $-ab u^2$. In $K$ their discriminants must therefore lie in $\{s,es\}$ modulo squares. Their product is $e$, a nonsquare in $K$ because $KF$ is biquadratic. Replacing $J$ by $-J$ if necessary, we can arrange for the $+\sqrt r$ eigenspace to have discriminant $s$.

Thus $\Theta=\lambda_*\theta$ for a binary $K$-form $\theta$ of discriminant $s$. Let $K$ act by $J$ and define $\theta$ uniquely by $\lambda(c\theta(x,y))=\Theta(cx,y)$ for $c\in K$ using the nondegenerate multiplication pairing. This is symmetric and $K$-bilinear by selfadjointness. On extension to $K$ the first block is a nonzero scalar multiple of $\theta$, which does not change its discriminant.

The ternary form $\an s\perp\theta$ has determinant a negative
square. Thus if $\theta=\an{x,y}$, the scalar $y$ is $-sx$ modulo
squares, and $\an s\perp\theta\simeq\phi_C$ for $C=(s,x)_K$. We have
\[
     [q_X]=[\lambda_*\phi_C]=-[\lambda_*N_C],
     \qquad X=\corestr_{K/k}C .
\]
Since $C$ and $R_K$ have the common slot $s$, $C+B_K=C+R_K$ has index at most two.
\end{proof}

\section{Root subgroups and transfer}

\begin{lem}[The centralizer of a root subgroup]\label{centralizer}
Let $\quat Q$ be a root subgroup of $G$. Its full centralizer is
simply connected of inner type $D_6$. The two restrictions of the
minuscule and adjoint modules over $\kk$ are as follows, with
numbers indicating dimensions of standard and minuscule modules.
\begin{align}
      56&=(2\otimes12)\oplus S_-,\label{branch}\\
      \mathfrak e_7&=\mathfrak{sl}_2\oplus\mathfrak{so}_{12}
                       \oplus(2\otimes S_+).\nonumber
\end{align}
Here $S_\pm$ denote the two half-spin modules.
\end{lem}
\begin{proof}
Over $\kk$ the centralizer of the coroot torus is a Levi with derived group $D_6$, generated by roots perpendicular to the chosen root. In the torus of the Levi the kernel of the root character is connected because the root is primitive in the weight lattice. It equals the maximal torus of that derived group. This proves the assertion for the full centralizer. The diagram action on $D_6$ is trivial because the two half-spin labels are distinguished by the restrictions of the minuscule and adjoint representations.
To verify the restrictions, take the roots orthogonal to $e_7+e_8$ in the usual $E_8$ model, choosing $e_7-e_8$ for the first root. The roots of inner product one with $e_7+e_8$ project to the weights of the $56$. In this model the $e_i$ are orthonormal. The roots of $E_8$ are the vectors $\pm e_i\pm e_j$ with $i<j$ and the half-sums $\tfrac12\sum_{i=1}^8\pm e_i$ with an even number of minus signs. The latter vectors give opposite parities in the two formulas.
\end{proof}

For a Galois-invariant irreducible representation over $\kk$ we
call the Brauer class of its descended endomorphism algebra its
\emph{descent class}. Choose intertwiners with its Galois conjugates.
The failure of the intertwiners to satisfy the cocycle relation is a
scalar factor set representing the class. Consequently classes add
under tensor product. A Galois-stable summand of multiplicity one
inherits the factor set of the full representation, by restricting
the intertwiners to the summand.

\begin{lem}[Descent classes]\label{descent}
If $B$ is the descent class of the vector module $12$ in
\eqref{branch}, then $B=D+Q$. The centralizer of $\quat Q$ is
$\Spin(A,\tau)$, where $A$ has degree twelve and class $B$,
and $\tau$ is orthogonal with trivial discriminant and Clifford
classes $Q,D$ corresponding respectively to $S_+,S_-$. In particular
$\ind B\mid4$, with equality if $\ind D=8$.
\end{lem}
\begin{proof}
The first line of \eqref{branch} gives $Q+B=D$ and the class $D$
on $S_-$. The second line has trivial descent class and gives $Q$
on $S_+$. The index of $B$ is a power of two dividing $12$.
If $\ind D=8$, the inequality $\ind D\le 2\ind B$ gives equality
$\ind B=4$.

The adjoint form of an inner group of type $D_6$ is the connected
automorphism group of such an algebra with orthogonal involution.
Over $\kk$ this is the description by the vector representation,
and descent through $\PSO_{12}$ gives the algebra with involution.
The two half-spin modules give its two Clifford components
\cite[Ch.~VI]{kmrt}.
\end{proof}

\begin{lem}[Uniqueness in degree twelve]\label{unique}
Two central simple algebras of degree twelve with orthogonal
involutions of trivial discriminant are isomorphic as algebras
with involution if their Brauer classes agree and their unordered
pairs of Clifford classes agree.
\end{lem}
\begin{proof}
Choose orientations, that is, orderings of the two Clifford components, so that the classes agree in order. The space of isomorphisms preserving the orientations is a torsor under the adjoint group of the first pair. Its obstruction to lifting through the simply connected cover is detected by the two half-spin characters, a basis of the character group of the split center of $\Spin_{12}$. The two characters identify the center with $\mu_2^2$, and applying them to the obstruction gives the differences of the two pairs of Clifford classes. Both differences are zero. Thus the torsor lifts to the simply connected group and is trivial by classical Serre II.
\end{proof}

\begin{lem}[Realizing the transfer]\label{real}
Let $K/k$ be quadratic. Assume $\ind B=4$, $D=B+Q$, and let $P,R,C$ satisfy \eqref{transferout}. Put $E=k\times K$ and let $U=(P,C)$ and $V=(R,C+B_K)$ as quaternion algebras over $E$, choosing degree-two representatives. Then
\[
 U+V=B_E,\qquad \corestr_{E/k}U=Q,\quad \corestr_{E/k}V=D .
\]
There exists a central simple algebra $A$ with orthogonal
involution $\tau$ of degree twelve, Brauer class $B$, trivial discriminant and Clifford classes $Q,D$ equipped geometrically with three orthogonal degree-four blocks coming from $(U,V)$. If $Q$ is already a root quaternion, this pair realizes its $D_6$ centralizer.
\end{lem}
\begin{proof}
First, $U+V=B_E$ on the two components of $E$. The identity
$\corestr U=P+\corestr C=Q$ follows from \eqref{transferout}, and
$\corestr V=3B+Q=D$ since $[E:k]=3$.

Use the division algebra of class $B$ with an orthogonal involution
$\tau_B$, for example the tensor product of the canonical involutions
of $P$ and $R$. On the free right $B_E$-line a suitable nonsingular hermitian form for this involution gives the adjoint pair
\[
                  (U,\gamma_U)\otimes (V,\gamma_V)
\]
with $\gamma$ denoting quaternion conjugation. The algebras $U\otimes_E V$ and $B_E$ have the same degree and Brauer
class on each component, so we may identify them. The tensor
involution is orthogonal. Its composite with $(\tau_B)_E$ is inner, and
since the involutions have the same type the implementing unit may
be taken symmetric. Thus the tensor involution is the adjoint of
\[
             h(x,y)=(\tau_B)_E(x)\,a\,y,\qquad
                  (\tau_B)_E(a)=a,\quad a\in B_E^\times .
\]
Transfer $h$ by applying $\operatorname{id}_B\otimes\Tr_{E/k}$.
The resulting form is nonsingular by the nondegenerate trace pairing.
It is defined on a free right $B$-module of rank three, with endomorphism
algebra $A$ of degree twelve. Over $\kk$, the three idempotents of
$E\otimes_k\kk$ separate the orthogonal blocks.

Write $F_0$ for the function field of the Severi--Brauer variety
of $B$. Over $F_0$ the algebra $B$ splits. Morita equivalence, applied
using the same primitive idempotent before and after scalar extension
to $E\otimes_k F_0$, carries our form to the trace transfer of a
four-dimensional form. The idempotent acts on the $B$-factor
and commutes with the trace in the $E$-factor. On each component the
four-dimensional form has square discriminant and Clifford class $U$,
by the degree-four correspondence. Its transfer has square discriminant
and Clifford class $(\corestr U)_{F_0}$ by compatibility of transfer
and corestriction. For this calculation the choice of the similarity factor
in Morita equivalence is immaterial, since rescaling a form in $I^2$
preserves its Clifford invariant. The discriminant equality descends since the field extension is regular. For the second, the Brauer kernel is generated by $B$ by Amitsur's theorem. The two Clifford classes add to $B$ by the relation for a degree-twelve orthogonal involution of trivial discriminant \cite[Theorem~9.12]{kmrt}, so they are precisely $Q$ and $D$. The last assertion follows from Lemmas~\ref{descent} and~\ref{unique}.
\end{proof}

Fix a root quaternion $Q$ with $\ind D=8$ and let $B=D+Q$.
Let $K=k(\sqrt r)$ be quadratic with $(r,-1)=0$ and $\ind B_K=2$.
The index of $D_K$ is at least four, so $Q_K$ must be division.
Choose $P,R,C$ by Proposition~\ref{transfer}, and use the three
blocks of Lemma~\ref{real}. As before $E=k\times K$,
$U=(P,C)$ and $V=(R,C+B_K)$.

\begin{lem}[The subgroup of type $D_4$]\label{four}
In the centralizer of $\quat Q$, the groups $\Res_{E/k}\quat U$
and $\Res_{E/k}\quat V$ give six mutually perpendicular geometric
roots. The connected centralizer of the three $V$ factors in $G$
is a simply connected $k$-group $M_4$ of type $D_4$. It contains
the first root and the three $U$ factors. Its diagram action
factors through $\operatorname{Gal}(K/k)$.
\end{lem}
\begin{proof}
In the centralizer of $\quat Q$, each of the three blocks gives two perpendicular roots. Their simply connected groups come from the two quaternion factors $U,V$. Left multiplication by $u\otimes v$ for elements of reduced norm one preserves the hermitian form since the adjoint involution takes $u\otimes v$ to its inverse. It thus preserves the transferred form. The homomorphism from $\Res_{E/k}(\quat U\times\quat V)$ to the special orthogonal group lifts uniquely to the spin group as the source is simply connected. Over $\kk$ these are the block inclusions of $\Spin_4$.

We centralize the three $V$ factors. We first identify the summand
of $S_+$ on which the three $U$ factors act.
Over $\kk$ the six perpendicular roots of $D_6$ can be written $e_{2j-1}\pm e_{2j}$ for $1\le j\le3$. Write $\varepsilon_j^\pm=e_{2j-1}\pm e_{2j}$. The weights of
the half-spin representations have the form
\[
       \frac12\sum_{j=1}^3 t_j\varepsilon_j^{\delta_j},
       \qquad t_j\in\{1,-1\},\quad \delta_j\in\{+,-\}.
\]
The parity of the number of negative $\delta_j$ selects the half-spin
module. For fixed $(\delta_1,\delta_2,\delta_3)$ these eight weights
are those of the tensor product of the three standard modules for
the selected roots. Each choice occurs once, with trivial action of
the other three factors. The summand on which precisely the three $U$ factors act
nontrivially is uniquely characterized by these restrictions. Since
the two collections of factors are defined over $k$, the summand
is Galois-stable even when the two embeddings of $K$ are exchanged.

The triple $U$ has projective descent class $\corestr U=Q$ by tensor induction. It occurs in $S_+$, since a multiplicity-one stable summand of $S_-$ would have class $D$. For the descent calculation, permutations of factors act by the ordinary tensor permutation. By Schur's lemma any other compatible intertwiners differ by scalars, leaving the class unchanged.

In the summand $\mathfrak{so}_{12}$, write the vector
representation as the orthogonal sum of the three four-dimensional
blocks. Its exterior square has the three block Lie algebras and the
three cross terms between blocks. The cross terms have no invariants
under the corresponding $V$ factors, while each block Lie algebra
contributes precisely the $\mathfrak{sl}_2$ of its $U$ factor.
The term $2\otimes S_+$ contributes just the tensor product selected
above with the standard module of the first root. Thus the centralizing
Lie algebra consists of four $\mathfrak{sl}_2$'s and the tensor
product of their four standard modules.

The roots perpendicular to the three $V$ roots are the eight signed roots of the four factors together with the sixteen half-sums with arbitrary signs. These form $D_4$. This subgroup is the derived group of the Levi centralizing the product of the three corresponding coroot tori over $\kk$, hence simply connected. The three $V$ factors are defined as a collection over $k$. Hence the identity component of their centralizer descends.

Over $K$ the four rank-one subgroups of $M_4$ are individually
defined. Choose a maximal $K$-torus in each. Their product in $M_4$ is
a maximal torus, since the four roots are independent and $M_4$ has
rank four. The Galois action over $K$ preserves each root pair, so
on this orthogonal basis it is a product of sign changes. Changing
one sign is reflection in that root and belongs to the Weyl group
of $M_4$. The induced action on the Dynkin diagram over $K$ is therefore
trivial.
\end{proof}

\begin{lem}[The kernel on four roots]\label{kernel}
The image $T$ of the four root groups in $M_4$ is
\[
       T=(\quat Q\times\quat P\times\Res_{K/k}\quat C)/\mu_2^{\rm diag}.
\]
Here $\Res_{K/k}$ denotes restriction of scalars and the diagonal
subgroup is the common central sign in the four geometric factors.
The central kernel of the map from $T$ to the product of adjoint
rank-one groups is
\[
                Z=(\mu_2\times\mu_2\times\Res_{K/k}\mu_2)/\mu_2^{\rm diag}.
\]
\end{lem}
\begin{proof}
The four perpendicular coroots have Gram determinant $16$,
whereas the $D_4$ coroot lattice has determinant $4$. The lattice
they span has index two, and their half-sum is a coroot by the root
description above. Evaluating the four coroots at the common sign
$-1$ therefore gives the identity in their product in $M_4$. This
accounts for the whole kernel, since its order is the lattice
index. Dividing the product of the four centers by this kernel
gives the asserted description of $Z$.
\end{proof}

\begin{lem}[Lifting a simultaneous twist]\label{lift}
Let $H=(r,h)$ with $h\in k^\times$ and assume that $Q_1=Q+H$
is quaternion. The adjoint torsor changing $(Q,P,C)$ to
$(Q_1,P+H,C)$ lifts to a $T$-torsor.
\end{lem}
\begin{proof}
The class $P+H=(r,ph)$ is quaternion. By Lemma~\ref{kernel},
the obstruction to lifting in $H^2(k,Z)$ is the image of
\[
                    (H,H,0)=(H,H,H_K).
\]
An adjoint torsor changing a quaternion $A_0$ to
$A_1$ has boundary $[A_1]-[A_0]$ for the cover by $\quat{A_0}$.
This follows by lifting its projective intertwiners and taking their
factor set. Apply this on the three factors and use Shapiro's lemma
on the restriction of scalars. Passing to $T$ pushes this boundary
forward by the quotient of the centers. Here $H_K=0$ by construction. The displayed class comes from $H^2(k,\mu_2)$ under the diagonal embedding, hence has zero image.
\end{proof}

\begin{prop}[A change at a cyclically embeddable quadratic field]\label{move}
Let $Q$ be a root quaternion of $G$ with $\ind D=8$ and set $B=D+Q$. Suppose $\ind B_K=2$ for $K=k(\sqrt r)$ quadratic with $(r,-1)=0$. Then every quaternion $Q_1=Q+(r,h)$, with $h\in k^\times$, is a root quaternion of $G$.
\end{prop}
\begin{proof}
Use Lemma~\ref{four} and choose a lift as in Lemma~\ref{lift}.
Its image in $H^1(k,M_4)$ is trivial by classical Serre II,
since the diagram action is trivial or quadratic. Conjugation by $T$
preserves the first root group and acts on it through the first
adjoint factor. Twisting its inclusion into $M_4$ by the lift and
trivializing the twisted $M_4$ gives a root subgroup with quaternion
$Q_1$ in $M_4\subset G$.
\end{proof}

\section{Joining two root quaternions over a common subfield}

We shall join two quaternions containing a common quadratic field by three changes of the preceding kind. The middle change uses that field. The following calculation makes the first and the last change possible over a second quadratic field.

\begin{lem}\label{bridge}
Suppose $Q=(d,c)$ and $R=(r,z)$ are quaternion algebras with $\ind(Q+R)=4$. There is a nonzero value $n$ of $n_{dr}$ such that $S=R+(d,cn)$ is quaternion.
\end{lem}
\begin{proof}
The six-dimensional form $\vartheta_6=\phi_R\perp\an{-d}\perp-c n_{dr}$ satisfies
\[
 [\vartheta_6]-[N_Q]=[-cd\,n_r]-[N_R]=[-cdz\,n_r].
\]
Here $n_d-n_{dr}=-d\,n_r$ in the Witt group, and $N_R$ is isometric to $-cd\,n_r n_z$ by universality. Consequently $\vartheta_6$ is isometric to $N_Q\perp(-cdz)n_r$ and is isotropic, since
$N_Q$ represents $cdz$. The class $d$ is not a slot of $R$, and $dr$ is nonsquare, since $Q$ and $R$ have no common quadratic splitting field. Thus $\phi_R\perp\an{-d}$ and $n_{dr}$ are both anisotropic. At an isotropic vector of $\vartheta_6$, the value $n$ of $n_{dr}$ is nonzero and $\phi_R$ represents $d x^2+cn$ for some $x\in k$. If this value is nonzero it is a common slot of $R$ and $(d,cn)$. If zero, $(d,cn)$ splits. In either case their sum is quaternion.
\end{proof}

\begin{prop}\label{three}
Assume $\ind D=8$, $Q=(d,c)$ a root quaternion of $G$, $d$ a sum of two squares. Let $Q'=(d,c')$ be \emph{any} quaternion with $\ind(D+Q')=4$. Then it too is a root quaternion.
\end{prop}
\begin{proof}
Put $B=D+Q$ and $B'=D+Q'$. If $Q=Q'$ there is nothing to do. Otherwise write $B=P+R$ and $B'=P'+R$ with a common quaternion $R$. To find the common summand, we compare the two Albert forms inside $q_D$. Since both classes have exponent two, subtracting the norm forms of $Q,Q'$ from $q_D$ gives $q_B,q_{B'}$ in the Witt group.

The form $q_D$ contains $\an{1,-d,-c}$ and $\an{1,-d,-c'}$ separately. For instance $q_B$ represents $-dc$, so it can cancel the last line of $N_Q$ in $q_B\perp N_Q$, leaving an eight-dimensional representative of $q_D$. The same cancellation in $q_{B'}\perp N_{Q'}$ shows that
$q_D$ contains the second ternary form. The two copies of $n_d$
inside $q_D$ are isometric, so Witt's extension theorem moves one
onto the other by an isometry of $q_D$. In its orthogonal complement choose vectors of norms $-c$ and $-c'$. They are independent since otherwise $c'/c$ would be a square and $Q'=Q$. Their span is anisotropic and has the form $-c n_h$ for some nonsquare $h$. Thus $c'/c$ is a norm from $k(\sqrt h)$ and
\[
       q_D=n_d\perp(-c)n_h\perp W,\qquad
       q_B\simeq W\perp\an{ch,-cd}.
\]
In the Witt ring one subtracts
$[N_Q]=[n_d]+[\an{-c,dc}]$ from $[q_D]$ and obtains the displayed
six-dimensional representative. The last plane has discriminant
$d h$ modulo squares. Therefore $B$ drops to index two over $k(\sqrt{dh})$. This is a field since $q_B$ is anisotropic. Also $(d,c'/c)$ splits there, since $d$ and $h$ have the same square class over this field and $c'/c$ is a norm from $k(\sqrt h)$. Take $P=(dh,p)$ in $B$ by \cite[Prop.~3.2]{barry}, and let
$R$ be its quaternion centralizer. By the description of the
relative Brauer group for a quadratic extension,
$(d,c'/c)=(dh,u)$ for some $u\in k^\times$. Thus
$P'=P+(d,c'/c)=(dh,pu)$ is quaternion, and
$P'+R=B+(d,c'/c)=B'$.

Write $R=(r,z)$ for a slot $r$ which is a sum of two squares, using Lemma~\ref{slots}. The sums $Q+R$ and $Q'+R$ have index four because $Q+R+P=Q'+R+P'=D$. Apply Lemma~\ref{bridge} independently on the two sides. This gives quaternions
\[
    S=R+(d,cn),\qquad S'=R+(d,c'n'),\qquad
                  n,n'\in \mathrm{N}_{k(\sqrt{dr})/k}k(\sqrt{dr})^\times .
\]
In particular $(d,n)=(r,n)$, and similarly for $n'$. The three changes are
\[
\begin{array}{c|c|c}
 \text{change}&\text{difference}&\text{initial complementary algebra}\\\hline
 Q\longrightarrow S &(r,zn)&P+R\\
 S\longrightarrow S' &(d,cc'nn')&P+(d,n)\\
 S'\longrightarrow Q' &(r,zn')&P'+(d,n')
\end{array}
\]
Every initial complementary algebra has index four, since its sum with a quaternion gives $D$ and it is itself a sum of two quaternions. They drop to index two on adjoining successively $\sqrt r,\sqrt d,\sqrt r$. In the last row use $(d,n')=(r,n')$. Both $r$ and $d$ are sums of two squares, so $(r,-1)=(d,-1)=0$. Proposition~\ref{move} applies at each row, in the indicated direction. This proves the assertion.
\end{proof}

\section{Completion of the argument}

\subsection{Constructing a form with a prescribed root}
We first construct one form with the required Tits class. Over
a quadratic field lowering the index to four, the known vanishing
theorem already identifies this form with the given group.

\begin{lem}\label{admissible}
Let $Q$ be any quaternion and $B$ a class of exponent dividing two and index at most four. There exists an orthogonal involution of trivial discriminant on a degree-twelve algebra of class $B$ whose two Clifford components have classes $Q$ and $D=B+Q$.
\end{lem}

\begin{proof}
First suppose $B$ has index four. Write $B=(r,p_0)+R_0$ with $r$ a sum of two squares, using Lemma~\ref{slots} on the first factor, and put $K=k(\sqrt r)$. Thus $\ind B_K=2$.

If $Q_K$ is division, Proposition~\ref{transfer} gives $P,R,C$
satisfying \eqref{transferout}.

If $Q_K$ is split, write $Q=(r,q)$. Choose $\gamma\in K^\times$ of norm $r$, possible since $(r,-1)=0$. Take $p,P,R$ as in Lemma~\ref{pencil} for this $\gamma$. Set $C=(p\gamma,pq)_K$. Then
\[
 \corestr C=(r,pq)=P+Q,\qquad
 \ind(C+B_K)\le2
\]
by the projection formula and the common slot $p\gamma$. In both cases Lemma~\ref{real} gives the result.

Now let $B$ be quaternion, possibly split. We seek three quaternions $U_i$ with sum $Q$ such that each $U_i+B$ is quaternion. If $\ind(B+Q)\le2$, use $Q,0,0$. Otherwise write $Q=(d,c)$ and consider $\psi=\phi_B\perp\an{-d}$. This form is anisotropic since $B$ and $Q$ have no common quadratic splitting field. As $[\psi]=[n_d]-[N_B]$, the form $\psi\perp-c\psi$ has class $[N_Q]$ by $I^3=0$. It is isotropic, so $\psi$ represents both $m$ and $cm$ for some $m\ne0$. Take
\[
                U_1=(d,m),\quad U_2=(d,cm),\quad U_3=0.
\]
Each of $B+U_1,B+U_2$ is quaternion by the six-dimensional test in the last paragraph of Lemma~\ref{pencil}. Take the orthogonal sum of the three degree-four blocks $U_i\otimes V_i$ with canonical involutions on the factors, where $V_i$ represents $U_i+B$. Concretely, use $M_2(B)$ as a fixed degree-four representative with any orthogonal involution. Each block is adjoint to a hermitian form on a free line, and we take their direct sum. As in Lemma~\ref{real}, passage to the generic splitting field of $B$ gives discriminant one and Clifford class $Q$ there, hence Clifford classes $Q,D$ over $k$.
\end{proof}

\begin{lem}\label{existence}
Let $Q$ be a quaternion algebra and $B\in\Br(k)[2]$ have index at
most four. There is a simply connected group of type $E_7$ with
Tits class $D=B+Q$ in which $Q$ is a root quaternion.
\end{lem}
\begin{proof}
Take the degree-twelve algebra with involution of Lemma~\ref{admissible},
orienting it so that the Clifford class for $S_+$ is $Q$.
Let $M$ be the image of $\SL_2\times\Spin_{12}$ in the split
adjoint group of type $E_7$. The adjoint action is faithful, so
\eqref{branch} identifies the kernel on this product with the
kernel of the character of its center on $2\otimes S_+$. Thus we have
a central extension
\[
   1\longrightarrow\mu_2\longrightarrow M
     \longrightarrow \PGL_2\times\PSO_{12}\longrightarrow 1.
\]
The quaternion and the oriented algebra with involution give a
torsor for the group on the right. Lift a representative cocycle
to a cochain in the simply connected product. Its central factor
set acts on $2$ and $S_+$ with Brauer classes $Q$ and $Q$,
respectively. Its image in $H^2(k,\mu_2)=\Br(k)[2]$ is therefore
$Q+Q=0$. After multiplying by a central cochain we obtain an
$M$-cocycle.

Twist the split simply connected group of type $E_7$ by the
induced adjoint cocycle. Its action on the first root subgroup
is through the given $\PGL_2$-torsor, giving $\quat Q$.
On the two summands of the $56$ the scalar obstruction classes
are $Q+B$ and $D$, respectively. They agree, and the central
character of this representation detects the Tits class. This
gives the required group.
\end{proof}

\subsection{Descent of a root subgroup}

\begin{lem}\label{root}
Write $\,{}_zG$ for the inner twist of $G$ by a cocycle representing $z\in H^1(k,G)$. If $\ind D=8$ and $L/k$ is quadratic with $\ind D_L=4$, then $G$ has a root quaternion containing $L$. If $G$ and $\,{}_zG$ have a common root quaternion for $z\in H^1(k,G)$, then $z=1$.
\end{lem}
\begin{proof}
We first obtain a parabolic over $L$. In Lemma~\ref{existence}
over $L$ take $Q$ split and $B=D_L$. The group obtained contains a
split root $\SL_2$ and has the same Tits class as $G_L$. The relative
adjoint torsor has zero central boundary, because the Tits classes
are equal. It lifts to a $G_L$-torsor, which is trivial by Gille's
index-four theorem \cite[Theorem~8.3.2]{gillebook}. Thus $G_L$ contains
a split root $\SL_2$.

A coroot of this subgroup defines an
$L$-parabolic. The perpendicular roots have type $D_6$ by
\eqref{branch}, so its type is the deletion of node $1$ in
Bourbaki's numbering. This type is self-opposite because the longest Weyl group element acts by $-1$ on the roots of $E_7$. We recall the descent of \cite[Lemme~14]{g01} for the trivial
cocycle. Let $\mathcal P$ be the variety of parabolics of this type and let
$\iota$ be the nonidentity element of $\operatorname{Gal}(L/k)$.
The existence of an $L$-point gives $\mathcal P_L$ an affine open cell over
$L$. Its Weil restriction contains a dense open affine space over $k$.
Over $\kk$ this restriction of scalars is the product of two copies
of $\mathcal P_{\kk}$. The locus of opposite pairs is nonempty and open,
and descends because opposition is symmetric. Since $k$ is infinite,
we can therefore choose $\mathfrak p\in \mathcal P(L)$ with $\mathfrak p$ opposite to $\iota\mathfrak p$. Their intersection gives a $k$-Levi form with split connected center over $L$ of dimension one. The connected centralizer of its derived group is a root $\SL_2$ form, as is seen from the perpendicular root system in \eqref{branch}. The connected center gives a split torus in that rank-one group over $L$. By the index assertion in Lemma~\ref{descent}, its quaternion is division. It is split by $L$ and hence contains $L$. In particular the
descent has preserved the chosen quadratic subfield, which will be
needed in Proposition~\ref{three}.

For the second assertion take the two $k$-maps from $\quat Q$. After identifying the twisted target with $G$ over $\kk$, these maps are conjugate by some $g\in G(\kk)$ since roots are conjugate and every automorphism of $\SL_2$ is inner. Write the first embedding as $i$ and the second, in these
coordinates, as $j=\operatorname{Int}(g)\circ i$. The relation
$\operatorname{Int}(z_\sigma)\circ\sigma(j)=j$ then says that the
cohomologous cocycle $g^{-1}z_\sigma\sigma(g)$ takes values in the
full centralizer of the initial root. By Lemma~\ref{centralizer} this is a simply connected group of type $D_6$, so its $H^1$ is trivial.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} in characteristic zero]
Only index eight needs consideration. Take any quaternion $Q'$ with $\ind(D+Q')=4$. At least one such quaternion exists by the decomposition of $D$. Use Lemma~\ref{slots} to choose a slot $d$ of $Q'$ which is a sum of two squares. For $L=k(\sqrt d)$, the index of $D_L$ is four since it is at most four and cannot drop by more than a factor of two. Lemma~\ref{root} produces a root quaternion $Q$ with this slot. Proposition~\ref{three} shows that $Q'$ too is a root quaternion. The converse index bound follows from Lemma~\ref{descent}. Any twist by a $G$-cocycle has the same $D$, since its adjoint cocycle has zero central boundary. It therefore has the same root quaternions. Lemma~\ref{root} proves triviality.

\end{proof}

\section{Realizing all admissible pairs}\label{pairs}

\begin{proof}[Proof of Theorem~\ref{classification}]
If $\ind(D+Q)\le4$, Lemma~\ref{existence} applied to $B=D+Q$
constructs a group of class $D$ with root quaternion $Q$.
Two inner forms with this same $D$ are isomorphic. The relative adjoint torsor has zero central obstruction, since the central character of the $56$ generates the character group of the center, and it therefore lifts to a simply connected torsor. The $H^1$ assertion just proved makes this torsor trivial. Consequently every admissible $Q$ occurs in every group with class $D$. Necessity follows from Lemma~\ref{descent}. Finally if $\ind D\le4$ one can take $Q$ split, and in index eight one can take any one factor of a triquaternion decomposition.
\end{proof}

\section{Change of characteristic and norm groups}\label{applications}

For a prime $\ell$ different from the characteristic of a field $k$,
$\cd_\ell k$ denotes the $\ell$-cohomological dimension of its absolute
Galois group. If $\operatorname{char} k=p>0$, we take $\cd_p k$ to be the
least $d\ge0$ such that $[k:k^p]\le p^d$ and $H_p^{d+1}(L)=0$ for
every finite extension $L/k$, or infinity if no such $d$ exists.
Here $H_p^{d+1}(L)$ is Kato's cokernel of the additive map
\[
 \Omega_L^d \longrightarrow \Omega_L^d/d\Omega_L^{d-1},\qquad
 x\,d\log y_1\wedge\cdots\wedge d\log y_d
 \longmapsto (x^p-x)\,d\log y_1\wedge\cdots\wedge d\log y_d.
\]
The differentials are absolute and $\Omega_L^{-1}=0$. In all
characteristics, $\cd k=\sup_\ell\cd_\ell k$.

\begin{proof}[Proof of Theorem~\ref{main} in positive characteristic]
The characteristic-zero result holds, in particular, for every
countable field of characteristic zero and cohomological dimension at
most two. Apply the transfer theorem of Izquierdo and Lucchini Arteche
\cite[Theorem~4.16 and Appendix~A]{ila} in type $E_7$. This proves the
claim about torsors.
\end{proof}

\begin{cor}\label{many}
Let $\cd k\le2$, and let $G$ be a semisimple simply connected $k$-group.
Suppose that none of its factors is of type $E_6$, $E_8$ or trialitarian
$D_4$. Then $H^1(k,G)=1$.
\end{cor}

\begin{proof}
Decompose $G$ over $\kk$ into its absolutely almost simple factors.
Each Galois orbit of factors descends to a Weil restriction
$\Res_{L/k} G_0$, where $L/k$ is the finite separable extension
corresponding to the stabilizer of one factor and $G_0$ is its $L$-form.
Shapiro's lemma identifies the corresponding pointed set with
$H^1(L,G_0)$. Since $\cd L\le2$, Theorem~\ref{main} applies to each
factor of type $E_7$. All other factors in the statement are covered by
\cite[Corollary~4.17]{ila}. For outer type $A$, types $B,C$ and
nontrialitarian type $D$, the result over imperfect fields is due
to Berhuy, Frings and Tignol \cite{bft}.
\end{proof}

There is also a consequence for the higher form of Serre's conjecture.
For a field $F$ let $K_q^M(F)$ denote its $q$th Milnor $K$-group. For
$q\ge1$ this is the quotient of the $q$th tensor power of $F^\times$
over $\mathbb Z$ by the Steinberg relations. We put $K_0^M(F)=\mathbb Z$.

\begin{cor}
Let $q\ge0$ and $\cd F\le q+2$. For a torsor $Z$ under a simply connected
absolutely almost simple $F$-group of type $E_7$ we have
\[
 \sum_{\substack{L/F\ \mathrm{finite}\\ Z(L)\ne\varnothing}}
     \mathrm N_{L/F} K_q^M(L)=K_q^M(F),
\]
where $\mathrm N_{L/F}$ denotes the norm in Milnor $K$-theory.
\end{cor}
\begin{proof}
The hypothesis in type $E_7$ of \cite[Theorem~4.13]{ila} at $q=0$
asks for zero-cycles of degree one on torsors over countable fields
of characteristic zero and cohomological dimension at most two.
Theorem~\ref{main} supplies rational points on all these torsors.
The cited transfer theorem gives the equality for every $q$.
\end{proof}

\par\medskip
{\small\noindent\textbf{Computational materials.} The \href{https://github.com/ContinuumCoder/Exceptional-Cases-in-Geometry-and-Representation-Theory/blob/428476da95445a7a3a45b9d9714ec4524a6e12d1/computations/08/README.md}{computational supplement on GitHub} provides supplementary checks of the root subsystem calculations in type $E_7$.\par
\smallskip\noindent\textbf{AI disclosure.} The author made substantial use of OpenAI's GPT-6.3 in developing the mathematical arguments and proofs, drafting and revising the manuscript, and writing and testing the code for the supplementary checks.\par
}

\end{document}